\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor,tikz}
\definecolor{inkblue}{RGB}{27,46,135}
\definecolor{rust}{RGB}{155,53,24}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={An Error in Copernicus’s Final Proof of Spherical Trigonometry},
pdfauthor={C. M. Hong},pdfstartview=FitH,pdfkeywords={Nicolaus Copernicus, De revolutionibus, Regiomontanus, spherical trigonometry, spherical triangles}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\dg}{^{\circ}}
\title[Copernicus's final proof of spherical trigonometry]{An Error in Copernicus's Final Proof\\ of Spherical Trigonometry}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026\qquad DOI\enspace\href{https://doi.org/10.5281/zenodo.25748759}{10.5281/zenodo.25748759}}
\begin{document}
\begin{abstract}
In the last proposition of Book~I of \emph{De revolutionibus}, Copernicus recovers the sides of a spherical triangle from its three angles. The theorem is true, but his instruction for drawing a perpendicular fails when exactly two angles are obtuse. Starting at either obtuse vertex sends the reader to the other. In our example both perpendiculars miss by $30\dg$. We give a one-sentence correction and determine when the points can be kept in the order shown in the diagram. Regiomontanus had already treated the exterior case correctly.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}

\section{The instruction and a counterexample}
Proposition~XV of \emph{De revolutionibus} I.14 closes Copernicus's treatment of spherical trigonometry. The three angles of $ABC$ are given, none right. Copernicus draws $AD$ perpendicular to $BC$. He qualifies his assertion that $AD$ falls inside the triangle as follows \cite[f.~26v]{C} (abbreviations expanded).
\begin{quote}
\itshape \dots\ nisi alter angulorum $B$ vel $C$ ad basim obtusus esset, \& alter acutus, quod si accideret, ab ipso obtuso deducendus esset ad basim.\par
\smallskip\normalfont
“\dots\ unless one of the base angles $B$ or $C$ is obtuse and the other acute. If this happens, the perpendicular should be drawn from that same obtuse angle to the base.”
\end{quote}
Suppose $A$ and $B$ are obtuse and $C$ is acute. Starting at $A$ sends us to $B$. The new base angles are $A$ and $C$, so the same instruction sends us back to $A$. In a plane triangle the first switch would suffice, since the two remaining angles must be acute.

On the unit sphere take
\[
 A=\left(\tfrac{\sqrt3}2,\tfrac12,0\right),\qquad
 B=\left(\tfrac1{\sqrt3},0,\sqrt{\tfrac23}\right),\qquad
 C=\left(-\tfrac{\sqrt3}2,\tfrac12,0\right).
\]
The vertices are linearly independent and lie in the open hemisphere $y+z>0$. We always take the minor arcs. Dot products give $AB=60\dg$ and $AC=BC=120\dg$. By the spherical cosine rule,
\[
 \cos A=\frac{\cos BC-\cos AB\cos AC}{\sin AB\sin AC}
 =-\tfrac13=\cos B,\qquad \cos C=\tfrac13.
\]
The only great circle through $B$ perpendicular to the equator is the meridian $y=0$. Its equatorial intersections have longitudes $0\dg$ and $180\dg$. The side $AC$ runs from $30\dg$ to $150\dg$. Each intersection misses the side by $30\dg$.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[thin,black!50] (-2.18,0)--(2.18,0);
\draw[rust,densely dashed,thick] (0:2.18) arc(0:30:2.18) (150:2.18) arc(150:180:2.18);
\draw[inkblue,line width=1.4pt] (30:2.18) arc(30:150:2.18);
\foreach \ang/\txt in {0/0,180/180}{
\fill[rust] (\ang:2.18) circle(1.7pt) node[below] {$\txt\dg$};}
\fill[inkblue] (30:2.18) circle(1.7pt) node[above right] {$A\ (30\dg)$};
\fill[inkblue] (150:2.18) circle(1.7pt) node[above left] {$C\ (150\dg)$};
\node at (0,1) {$AC=120\dg$};
\node[anchor=west,text width=6cm,align=left,font=\footnotesize] at (3.65,.90)
{\textsc{Figure 1.} Half the equator seen from the north pole. The plane of the meridian through $B$ cuts the equatorial plane along the diameter shown. Both feet lie outside the solid arc.};
\end{tikzpicture}
\end{center}

\newpage
\section{Which perpendicular to draw}
\textbf{The correction.} \emph{Draw the perpendicular from a vertex for which the two base angles are both acute or both obtuse.} Among three nonright angles there is always such a pair. In the example this selects $C$. Write $a=BC$, $b=CA$, $c=AB$, and assume throughout that the three unit vectors are linearly independent. The following classical criterion \cite[IV.8]{R} also gives the length distinction needed below.

\begin{lemma}\label{foot}
The perpendicular from $A$ has an interior foot on $BC$ exactly when $B$ and $C$ are both acute or both obtuse. The interior altitude is shorter than a quadrant in the first case and longer in the second.
\end{lemma}
\begin{proof}
The orthogonal projection of $A$ onto the plane spanned by $B,C$ is
\[
 P=\frac{(\cos c-\cos a\cos b)B+(\cos b-\cos a\cos c)C}{\sin^2 a}.
\]
Indeed $A-P$ is perpendicular to both $B$ and $C$. By the cosine rule the coefficients have the signs of $\cos C$ and $\cos B$, respectively. Neither vanishes. The perpendicular great circle passes through the poles of $BC$ and intersects the plane of $BC$ along the line spanned by $P$. Thus the feet are $\pm P/\|P\|$.

The open arc $BC$ consists of normalized positive linear combinations of $B,C$. It contains $P/\|P\|$ when both angles are acute and $-P/\|P\|$ when both are obtuse. In the mixed case it contains neither. Finally $A\cdot(\pm P/\|P\|)=\pm\|P\|$.
\end{proof}

Thus in the example the perpendicular from $A$ also misses. From $C$ it reaches the midpoint $M=(A+B)/\sqrt3$ of $AB$. Indeed $C\cdot(A-B)=0$ and $C\cdot M=-1/\sqrt3$. Hence $CM>90\dg$. The strict signs of the three angle cosines persist under small perturbations, so the failure occurs on an open set.

\subsection*{Recovering the sides without changing any vertex}
Relabel the selected apex $A$. Put $u=\angle BAD$, $v=\angle DAC$, $h=AD$, $p=BD$, $q=DC$. Then $u+v=A$ and $p+q=a$. In the two right triangles the spherical cosine and sine rules give
\begin{equation}\label{right}
\cos B=\sin u\cos h,\quad \sin u=\frac{\sin p}{\sin c},\quad
\cos u=\frac{\sin h\cos p}{\sin c},\quad \cos c=\cos h\cos p,
\end{equation}
and likewise with $(B,u,p,c)$ replaced by $(C,v,q,b)$. By Lemma~\ref{foot}, $\cos h\ne0$. Cancelling it gives the ratio used to divide the known angle in XV,
\[
 \frac{\sin u}{\sin v}=\frac{\cos B}{\cos C}
 =\frac{\sin|90\dg-B|}{\sin|90\dg-C|}.
\]
This is the problem of Proposition~XIV. Substituting $v=A-u$ gives
\[
 \cot u=\frac{\cos C+\cos B\cos A}{\cos B\sin A},\qquad
 h=\arccos\frac{\cos B}{\sin u}.
\]
Take each inverse cotangent in $(0\dg,180\dg)$. With $v=A-u$, use
\[
 \cot p=\frac{\cos u}{\sin h\sin u},\qquad
 \cot q=\frac{\cos v}{\sin h\sin v}.
\]
Since the foot is interior, $u,v,p,q$ lie strictly between $0\dg$ and $180\dg$. Lemma~\ref{foot} fixes the sign of $\cos h$, and nondegeneracy gives $\sin h>0$. No denominator vanishes. The three sides are therefore
\[
 a=p+q,\qquad b=\arccos(\cos h\cos q),\qquad c=\arccos(\cos h\cos p).
\]
The inverse cotangent gives a unique answer even when a base segment is a quadrant or longer. The distinction from the diagram is already visible in Section~1, where the only interior altitude $CM$ exceeds a quadrant.

\newpage
\section{What the text requires}
\subsection*{An exterior foot}
In the 1542 Wittenberg printing of \emph{De lateribus et angulis triangulorum}, edited by Rheticus, XV already directs the reader to draw the perpendicular \emph{ab ipso obtuso} \cite[images 26--27]{W}. Its first figure puts $D$ between $B$ and $C$. Its second puts the points in the order $D,C,B$, with $D$ outside the side. The text then ends at \emph{assequemur}, followed by \emph{Finis}. The instruction to switch vertices thus predates the Nuremberg edition of 1543. Zeller and Zeller identify the passage from \emph{et alter acutus} through \emph{ad basim}, including \emph{ab ipso obtuso}, as a marginal replacement in Copernicus's autograph \cite[p.~4 and p.~62, apparatus to lines~13--14]{Z}.

The same editors record a separate cancellation at the end of the proof \cite[p.~63, apparatus to line~2]{Z}. The sentence begins \emph{Quod si extra triangulum ceciderit $AD$} (“But if $AD$ falls outside the triangle”). It says the same argument will apply. The 1542 printing preserves the exterior figure without that sentence. Can one in fact use the same division of the apex angle?

In Figure~1 take the foot at $0\dg$. The rays from $B$ to $A$ and $C$ lie on the same side of the meridian. Let $x,y$ be their respective angles with the ray to the foot. The unit tangent towards the foot is $T=(\sqrt{2/3},0,-1/\sqrt3)$. Hence
\[
 \cos x=\frac{A\cdot T}{\sin AB}=\sqrt{2/3},\qquad
 \cos y=\frac{C\cdot T}{\sin BC}=-\sqrt{2/3}.
\]
Consequently $y-x=B$ but $x+y=180\dg$. Proposition~XIV splits a known arc in a given ratio of sines. Using $B$ as the sum would give two equal angles, since $\sin x=\sin y$. The result $x=y=B/2$ contradicts $y-x=B$.

Regiomontanus IV.33 solves the same three-angle problem \cite[pp.~259--261]{R}. He uses the sum for an interior foot. For an exterior foot he keeps the ratio of sines and uses the known difference, invoking IV.24. Stamm \cite[pp.~13--14, 17]{S} notes a separate ambiguity in congruence, the cancellation and figure in XV, and the parallel with IV.33. In 1566 Pedro Nunes criticized VIII, XI and XII of the same chapter \cite[pp.~104--105]{N}. See also Leit\~ao \cite[pp.~70--72]{L}. Those objections concern insufficient data. In XV the data suffice, but the chosen perpendicular can miss.

\subsection*{The complementary arcs}
On f.~27r Copernicus calls $FE,EG$ \emph{residua, quibus anguli $A$ \& $B$ differunt à rectis}, “the remainders by which the angles $A$ and $B$ differ from right angles.” We follow the editors in correcting $A,B$ to $B,C$ \cite[p.~62, line~28]{Z}. This lettering issue is independent of the vertex rule on f.~26v.

The word \emph{residua} suggests subtraction. Delambre \cite[pp.~99--100]{D} writes $FE=90\dg-B$ and $GE=90\dg-C$, as does Rosen in words \cite[p.~50]{E}. This direction of subtraction presupposes acute base angles. With $C$ as apex in our example, both base angles equal $\arccos(-1/3)$, giving a remainder of about $-19.47\dg$. Unsigned differences give exactly the sines needed in Section~2. Neither reading rescues the vertex rule.

\subsection*{The order of the points}
Copernicus completes three quadrants $BAF,CAG,DAE$ and identifies the auxiliary angles with $BAD,CAD$ by vertical angles. We call the construction \emph{ordered} if $D$ is interior and $A$ lies strictly between the endpoints of each of the three quadrants. The calculation in Section~2 works even when this order fails.

\begin{proposition}\label{order}
Some labeling gives an interior foot $D$ and all three ordered quadrants if and only if at least two sides are shorter than $90\dg$.
\end{proposition}
\begin{proof}
The first two quadrants require $c,b<90\dg$. Conversely, take $a$ longest, so $b,c<90\dg$. If $\cos a\leq0$, both coefficients in the projection formula are positive. Otherwise
$\cos b-\cos a\cos c\geq\cos a(1-\cos c)>0$,
and similarly with $b,c$ exchanged. Thus $D=P/\|P\|$ is interior and $AD<90\dg$. Each of $BA,CA,DA$ can now be extended through $A$ to a quadrant.
\end{proof}

\newpage
\section{Preserving the diagram}
An ordered construction forces acute base angles by Lemma~\ref{foot}. We can ensure this in advance.

\begin{theorem}\label{fix}
Choose as $A$ any vertex whose angle is closest to $90\dg$. If both base angles are obtuse, replace $A$ by its antipode. If just one is obtuse, replace the \emph{acute base vertex} by its antipode. Otherwise do nothing. The ordered construction then works at the chosen apex or its replacement.
\end{theorem}
\begin{proof}
Replacing a unit vector by its negative preserves independence. At that vertex the other two vectors have unchanged projections onto its orthogonal complement. At the other vertices the tangents towards it reverse. Thus its angle is preserved and the other two are supplemented. No right angle is introduced. Both new base angles are acute and the absolute cosines are unchanged. Since $|\cos A|=\sin|90\dg-A|$, the choice of apex gives, in the new labels,
\[
 |\cos A|\leq\min(\cos B,\cos C),\qquad \cos B,\cos C>0.
\]
By a classical comparison \cite[p.~147, Thm.~15]{J}, $b,c<90\dg$. Indeed, the dual cosine rule gives
\[
 \cos b=\frac{\cos B+\cos C\cos A}{\sin C\sin A}
 \geq\frac{\cos B(1-\cos C)}{\sin C\sin A}>0.
\]
Interchanging $B,C$ gives $\cos c>0$. Lemma~\ref{foot} gives an interior foot with $h<90\dg$, so the three extensions exist at this apex.
\end{proof}

\noindent\textit{Recovery.} By \eqref{right}, $p,q,u,v<90\dg$. We may therefore use acute inverse tangents, with
\[
 \tan u=\frac{\cos B\sin A}{\cos C+\cos B\cos A},\qquad
 \tan p=\sin h\tan u,\qquad \tan q=\sin h\tan v .
\]
The bound for $\cos c$ gives $\cos C+\cos B\cos A>0$. Undo any replacement by supplementing its two incident sides. In Section~1 all three angles tie. Replacing $C$ by $-C$ gives three sides of $60\dg$.

\smallskip\noindent{\footnotesize\textbf{Supplementary material.} The Lean~4.28.0 supplement includes \texttt{Copernicus.lean}, build instructions and the axiom report. The two reconstruction theorems are \texttt{Sphere.vectorPlain} and \texttt{Sphere.unitSphereRecovery}.\par}
\smallskip\noindent{\footnotesize\textbf{Declaration of generative AI use.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research.\par}

\end{document}